\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\FS}{\operatorname{FS}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\eps}{\varepsilon}
\title{Weak mixing and small polynomial multiple intersections on finite-sums sets}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For any finite family of distinct integer polynomials, including zero and at least two nonzero polynomials, all with zero constant term, we construct weakly mixing examples with polynomial multiple intersections bounded above by $\exp(-c\log^2(1/\delta))$ on an infinite finite-sums set, where $\delta$ is the prescribed small measure of the base set. In one input dimension the finite-sums set can be chosen inside any prescribed positive IP set. This answers the ergodic realization question of Bergelson and Zelada, with weak mixing in place of ergodicity. A strictly ergodic model gives examples in the integers with exact uniform density and answers Zelada's upper Banach density question. We classify generic joint limits at arbitrary integer sequences, treat prescribed block generators and proper-subconfiguration independence, and give an explicit fixed-generator example with neither block extraction nor deletion of initial generators.
\end{abstract}

\section{Results and context}
For a sequence $(a_j)$ in an abelian group, let $\FS(a_j:j\ge J)$ be the set of sums over nonempty finite subsets of $\{J,J+1,\ldots\}$. An IP set contains a set of this form. IP convergence of a function of the sum means convergence uniformly over finite index sets as their minimum tends to infinity. All measure spaces and transformations are taken modulo null sets.

\begin{theorem}\label{thm:weak}
Let $p_0=0,p_1,\ldots,p_\ell\in\Z[x_1,\ldots,x_d]$ be distinct, with $p_i(0)=0$ and $\ell\ge2$. There are $c,\delta_0>0$ such that each $0<\delta<\delta_0$ admits an invertible weakly mixing probability-preserving transformation $T$, a set $A$ of measure $\delta$, and an infinite finite-sums set $I\subset\Z^d$ satisfying
\[
 \sup_{n\in I}\mu\left(\bigcap_{i=0}^\ell T^{-p_i(n)}A\right)
 < \exp\bigl(-c(\log(1/\delta))^2\bigr).
\]
When $d=1$, $I$ can lie in any prescribed IP set generated by positive integers.
\end{theorem}

\begin{theorem}\label{thm:comb}
Let $Q_0=0,Q_1,\ldots,Q_\ell:\Z^d\to\Z^s$ be distinct integer-coefficient polynomial maps with $Q_i(0)=0$ and $\ell\ge2$. For each sufficiently small $\delta>0$ there is $E\subset\Z^s$ with uniform density $\delta$, such that every finite intersection of translates has uniform density. Write
\[
 C_E(n)=d_U\left(\bigcap_{i=0}^\ell(E-Q_i(n))\right).
\]
There is an infinite finite-sums set $I$ on which $\sup_I C_E<\exp(-c(\log(1/\delta))^2)$, and for every $\eps>0$,
\[
 d^*\{n\in\Z^d:|C_E(n)-\delta^{\ell+1}|\ge\eps\}=0.
\]
Here uniform density $d_U$ is convergence to the same value along every Følner sequence and $d^*$ is upper Banach density.
\end{theorem}

For small enough $\delta$, taking $\eps=\delta^{\ell+1}/2$ shows that the near-independent large-intersection set is almost IP* (one can add a set of zero upper Banach density to obtain an IP* set) but is not IP*. Theorem~\ref{thm:weak} answers Question 1.11 of Bergelson--Zelada \cite{BZ}; their Theorem 8.1 already gives fixed-power upper bounds in probability-preserving systems without the ergodicity requirement. Theorem~\ref{thm:comb} answers Question 1.12 of Zelada \cite{Z} in its one-dimensional setting, and applies also to distinct, potentially dependent polynomials and vector outputs. The avoidance construction is Behrend's sphere method, not a new additive-combinatorial bound. We do not answer \cite[Question 1.21]{BZ}, which concerns a positive threshold allowed to depend on a fixed system and set.

\section{A finite-fiber joining construction}
Let $Y$ be a standard atomless probability space, let $K$ be a finite abelian group, and equip $X=Y\times K$ with product probability, uniform on $K$. Define $R_b(y,u)=(y,u+b)$, and let $\mathcal C$ be the centralizer of the finite action $R$ inside the probability-preserving automorphism group, with its weak topology. This is a Baire space: a complete metric can be obtained by adding weighted symmetric-difference terms for images and inverse images of a countable dense family in the measure algebra. A Cauchy pair of limits extends by continuity to inverse measure-algebra isomorphisms. The centralizer is closed.

\begin{lemma}\label{lem:braire}
Fix $D\ge1$, a subgroup $H\le K^D$, and an infinite set $M\subset\N$. For a residual set of $T\in\mathcal C$ one can choose $n\to\infty$ in $M$ along which, simultaneously for all integer polynomials $q$ of degree at most $D$,
\[
 (T^{q(n)}x)_q \ \longrightarrow\
 \left(T^{q(0)}R_{\sum_{j=1}^D q_j z_j}x\right)_q
 \qquad\text{in finite-dimensional law},
\]
where $q_j$ is the coefficient of $X^j$ and $z$ is uniform in $H$, independent of $x$. The convergence holds on all measurable rectangles. One may impose a countable list of such requirements and also require $T$ to be weakly mixing.
\end{lemma}

\begin{proof}
For a finite test of rectangles from a countable dense algebra, positive tolerance and lower bound on $n$, the existence of a suitable $n\in M$ is open by continuity of multiplication and inversion in the weak topology. To prove density near $T_0$, refine a finite partition $\mathcal P$ by the test sets, those determining the neighborhood (including their images under $T_0$), all their translates under $R$, and the fibers of $X$. For any large $n\in M$ model an automorphism $S$ on independent $(x,z,h)$, with $h$ uniform in $[0,n^{D+1})\cap\Z$, by increasing $h$ cyclically. Let $h_j$ be the base-$n$ digits and observe
\[
 W(x,z,h)=T_0^{h_0}R_{\sum_{j=1}^D h_j z_j}x.
\]
For all the tested $q$, including $q=0,1$, the bounds $0\le h_j+q_j<n$ hold jointly outside a set of probability $O(1/n)$. On that event,
\[
 W\circ S^{q(n)}=T_0^{q_0}R_{\sum_{j=1}^D q_jz_j}W .
\]
Conditionally on $(z,h)$, $W$ has exactly the desired marginal. The action of $R$ on the model is on $x$ alone. The partition $W^{-1}\mathcal P$ has corresponding atom measures and free orbits of positive-measure atoms: distinct fiber labels ensure freeness. An equivariant measure-space isomorphism $J$ matching its atoms to $\mathcal P$ is obtained on one atom per orbit by atomlessness and then extended by $R$. Thus $JSJ^{-1}\in\mathcal C$, and the $q=1$ comparison places it in the given neighborhood. Its rectangle probabilities approach the right-hand side computed with $T_0$ and hence, by continuity, satisfy the required tolerance with $T=JSJ^{-1}$. Baire category and a diagonal sequence give the asserted limits; approximation in measure of individual sets is uniform in all the joint laws because the marginals are fixed.

For residual weak mixing use a second finite model: let $0\le h<n$, take an independent two-sided iid sequence $(x_k)$ with law $X$, advance $h$ by one, and shift the sequence on wraparound. Observe $W=T_0^h x_0$ and use the same equivariant matching, with $R$ acting diagonally on the sequence. At time $1$ the transition error is at most $1/n$; at time $n$ the pair of observations has product law. Density and Baire give a common subsequence along which all two-point correlations converge to their independence values. A nonconstant eigenfunction would have a nonzero constant absolute autocorrelation along all times. Thus these transformations are weakly mixing.
\end{proof}

\begin{lemma}\label{lem:ip}
For $K,D,H$ as above, there are a weakly mixing $T$ and a rapidly growing positive sequence $(n_j)$ such that
\[
 \operatorname{IP\!-\!lim}_{F}
 (T^{p(n_F)}x)_p
 \overset{\rm law}= (R_{\sum_{k=1}^D p_kz_k}x)_p,\qquad
 n_F=\sum_{j\in F}n_j ,
\]
for all zero-constant integer polynomials $p$ of degree at most $D$. The generators can be taken to be successive disjoint finite block sums of any prescribed positive integer sequence.
\end{lemma}

\begin{proof}
Put $e=\exp K$. Group any prescribed positive sequence successively into finite disjoint blocks with sums divisible by $e$, using repeated residue classes of prefix sums. In each resulting tail the set of its successive prefix sums is infinite. Include these countably many sets as choices of $M$ in Lemma~\ref{lem:braire}; without a prescribed sequence use $M=e\N$. For a finite rectangle test with polynomials $p_i$ and sets $A_i$, write $\langle p,w\rangle=\sum_{k=1}^D p_kw_k$ and define
\[
 f_t(w)=\int\prod_i 1_{A_i}
       \left(R_{\langle p_i,w\rangle}T^{p_i(t)}x\right)\,d\mu(x)
 \quad(w\in H).
\]
Let $\mathcal P f$ be the constant function equal to the average over $H$. If $e\mid t$, the positive-degree coefficients of $p_i(X+t)$ agree with those of $p_i(X)$ modulo $e$. By Lemma~\ref{lem:braire}, after a finite list of previous generators one can choose $n_j$ from the unused tail so that for each existing sum $t$, including zero, and for the first $j$ tests in a countable dense list,
\[
 \|f_{t+n_j}-\mathcal P f_t\|_\infty<\eta_j.
\]
Here $\sum_j\eta_j<\infty$, and any finite growth lower bound can be imposed. Iterating in increasing index order and using contractivity and $\mathcal P^2=\mathcal P$ gives $\|f_{n_F}-\mathcal P f_0\|_\infty\le\sum_{j\in F}\eta_j$ once all indices of $F$ are past the entry of the test. Evaluate at $w=0$ and extend from the dense algebra by fixed marginals.
\end{proof}
One may simultaneously use all degrees for the target $z_k=b^kz$ with fixed integer $b$ and uniform $z\in K$: impose Lemma~\ref{lem:braire} for every degree and use the same diagonal testing. The resulting time-$p$ translation is $R_{p(b)z}$.

\section{Quantitative avoidance and uniform-density models}
\begin{proof}[Proof of Theorem~\ref{thm:weak}]
The product of the nonzero differences $p_i-p_j$ is nonzero, so choose $v\in\Z^d$ for which the integers $a_i=p_i(v)$ are all distinct. Apply Lemma~\ref{lem:ip} to $p_i(vX)$, $K=\Z/P\Z$ for a large prime $P$, and the diagonal subgroup of $K^D$. The limiting translations are $R_{a_i z}$ for a common uniform $z$. In the prescribed one-dimensional IP set case use $p_i(X)$ and the target $z_k=v^kz$ instead.

Choose three of the $a_i$ in increasing order $a<a'<a''$, and put $u=a'-a$, $w=a''-a'$, and $L=u+w$. There exists $B\subset\Z/P\Z$ with density at least $\exp(-C\sqrt{\log P})$ such that $x+az,x+a'z,x+a''z\in B$ implies $z=0$. Indeed, put $m=\lfloor\sqrt{\log P}\rfloor$, $h=\lfloor P^{1/m}/(2L)\rfloor$, and use numbers with $m$ base-$Lh$ digits from $\{0,\ldots,h-1\}$. Retain the largest level set of the sum of the squared digits. It has at least $h^m/(mh^2+1)$ elements. The lower bound on density follows from $h\ge P^{1/m}/(4L)$ for large $P$. For any putative three-term configuration the congruence is $w b_1+u b_3=L b_2$. Both sides are less than $L(Lh)^m<P$, and because the digit sums are less than $Lh$, the congruence becomes the same identity in the digit vectors. Strict convexity of the sphere forces equality of the three vectors. Take $P>L$ to deduce $z=0$.

Put $s=\log(1/\delta)$ and choose fixed $\gamma>0$ so small that $C\sqrt{\gamma}<1/2$. Bertrand's postulate gives a prime between $\exp(\gamma s^2)$ and $2\exp(\gamma s^2)$ for all sufficiently large $s$. Then $|B|/P>\delta$. By atomlessness choose $A\subset Y\times B$ of measure $\delta$. In the limiting joint law, all memberships force $z=0$, and conditional on $z=0$ have probability $\delta$. Thus the limiting intersection is exactly $\delta/P$. Delete finitely many generators so that all remaining finite sums have intersection less than $2\delta/P$, and take $c=\gamma/2$. In the unrestricted multidimensional case multiply each generator by $v$ (which is nonzero). The argument also applies to every subconfiguration of size at least three on the same finite-sums set: take the largest required gap in the no-carry construction, impose the finitely many weighted identities, and test all subconfigurations in the finite-sums limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comb}]
Choose a primitive integer linear functional $\lambda:\Z^s\to\Z$ such that $p_i=\lambda Q_i$ are distinct. Such a choice avoids a finite union of proper rational subspaces; divide the selected coefficients by their greatest common divisor. Use Theorem~\ref{thm:weak}. By the Jewett--Krieger theorem \cite{Weiss}, the invertible ergodic system has a strictly ergodic Cantor model $(Z,S,\nu)$. Approximate the image of $A$ by an exact-measure set $V$ with $\nu(\partial V)=0$ and arbitrarily small symmetric difference. First approximate by a clopen set. Then trim the excess, or add the missing measure from its clopen complement, using a continuous injection of the Cantor space into the line: the distribution function of the restricted atomless measure is continuous and cutting at the desired level adds at most one point to the boundary. A change of measure $\eta$ changes every $(\ell+1)$-fold intersection by at most $(\ell+1)\eta$, uniformly in the times. Choose $\eta$ within the strict margin of Theorem~\ref{thm:weak}.

Fix $x\in Z$ and set $E=\{m:S^{\lambda(m)}x\in V\}$. Every weak limit of empirical orbit measures over any Følner sequence in $\Z^s$ is $S$-invariant by surjectivity of $\lambda$. By unique ergodicity it is $\nu$. Finite intersections of translates of $V$ have null boundary, so all desired uniform densities are exactly the corresponding intersection probabilities, including $C_E(n)$.

For the exceptional-set assertion we give the polynomial weak-mixing argument. In a weakly mixing system let $U f=f\circ S$. If $q_1,\ldots,q_k$ are nonconstant integer polynomials with pairwise nonconstant differences, then for bounded $f_i$ and any Følner sequence $\Phi_N\subset\Z^d$,
\[
 \frac1{|\Phi_N|}\sum_{n\in\Phi_N}\prod_i U^{q_i(n)}f_i
 \longrightarrow \prod_i\int f_i\,d\nu
 \quad\text{in }L^2 .
\]
To prove this, use PET induction on the lexicographically ordered numbers of different top homogeneous parts at each degree, from high degree down. Expand around means so each remaining factor has mean zero and there is at least one factor. For the correlation of the product at $n+h$ with that at $n$, shift by $-q(n)$ for a polynomial $q$ of lowest degree. The new polynomials are $q_i(n+h)-q(n)$ and $q_i(n)-q(n)$, of strictly lower PET type after constants are moved to functions and terms with constant difference are combined. Indeed the top parts above $\deg q$ are unchanged and at degree $\deg q$ one top part disappears. For distinct $i$, accidental equality modulo constants of shifted and unshifted terms occurs only for shifts in a proper algebraic set, by specializing at $h=0$; for one $i$ the two terms have nonconstant difference for generic $h$ whenever $\deg q_i\ge2$, by the top directional derivative. For such $h$, if a nonlinear term is present, its shifted test function stays mean zero and separate, so the induction limit of the correlation average vanishes. The exceptional shifts have zero density in expanding boxes, by induction on the number of variables. If all terms are linear the limiting absolute correlation is bounded by a constant times $|\langle U^{q_i(h)-q_i(0)}f_i,f_i\rangle|$ for any one $i$. This has vanishing box mean by Cauchy--Schwarz and the mean ergodic theorem for the product system: the nonzero linear form maps onto a finite-index subgroup of $\Z$, and every nonzero power of a weakly mixing transformation is weakly mixing. Finally replace the average of the product using Følner invariance by its average over translates $h$ in a fixed box. After Cauchy--Schwarz the squared norm is bounded by the double box average of the absolute correlation limits at differences $h-h'$. Enlarging the box makes this zero. This closes the induction, including the base case of an empty polynomial family.

Apply the assertion to $S$ and $S\times S$ with the pertinent indicator functions and then multiply by the time-zero indicator and integrate. Over every Følner sequence in $\Z^d$, the first and second moment of $C_E$ converge to $\delta^{\ell+1}$ and $\delta^{2(\ell+1)}$, respectively. Chebyshev gives zero density of each exceptional set along every Følner sequence, hence zero upper Banach density.
\end{proof}

\section{Generic joint limits and interpolation}
The weak mixing construction above uses a specific finite-group model. We next describe a separate result about generic automorphisms, with no assumptions on the relative growth of the supplied time sequences.

\begin{theorem}\label{thm:generic}
Fix countably many integer sequences $\phi_j(n)$, $j\ge1$. Let $L=\bigoplus_{j\ge0}\Z e_j$, and set $\rho_n(e_0)=1$ and $\rho_n(e_j)=\phi_j(n)$. Write $R_n=\ker\rho_n$. On a residual set of invertible probability-preserving maps $T$ of a standard atomless space $(X,\mu)$, all subsequential limits of
\[
 \left(R_n,\Law((T^{\rho_n(g)}x)_{g\in L})\right)
\]
are exactly the following pairs $(R,\nu)$. The relation $R$ is a subsequential limit of $R_n$ in the topology of pointwise indicators, and $\nu$ is the lift from $\Gamma=L/R$ of a stationary process $(Z_g)_{g\in\Gamma}$ with marginal $\mu$ and
\[
 Z_{g+u}=T Z_g\quad\text{almost surely for all }g,\qquad u=e_0+R.
\]
The coordinates are regarded in a Cantor model of the underlying probability space, so laws use weak convergence, equivalently convergence on measurable rectangles with the given marginals.
\end{theorem}

\begin{proof}
Stationarity, marginal constraints and equality of the coordinates dictated by $R$ are closed. The $(g,g+u)$-marginal has the fixed graph law of $T$ at every finite stage, so the displayed graph identity holds in the limit. Convergence on clopen rectangles implies convergence on all measurable rectangles by approximation and fixed marginals. Necessarily $u$ has infinite order because nonzero $k e_0$ is never in $R_n$.

Conversely fix $T_0$ and a pair of the claimed form, and restrict to $R_n\to R$. Let $E\subset\Gamma$ be the finite set of test-coordinate images, with $0,u$ included. Choose a finite $B\subset\Gamma$ for which
\[
 \left|\bigcap_{g\in E}(g+B)\right|/
 \left|\bigcup_{g\in E}(g+B)\right|>1-\eps .
\]
One may take boxes times the finite torsion group in the finitely generated subgroup generated by $E$. Pick representatives in $L$ of the finitely many elements of $E\cup B\cup(E+B)$; for large $n$, their values under $\rho_n$ define an injective map $\sigma$ on this set, satisfying $\sigma(g+b)=\sigma(g)+\sigma(b)$ as needed, and matching the exact values of the test words, since all these finitely many relations and nonrelations stabilize.

At each integer position $a$, independently place a continuous uniform priority and an independent sample $(Z^a_g)$ with the target law. Let $S$ be the left shift on this product space. From position $h$ select the least priority in $h+\sigma(B)$, say $a=h+\sigma(b)$, and observe $W_h=Z^a_{-b}$. Thus $W_h=W_0\circ S^h$, with fixed marginal $\mu$. With probability greater than $1-\eps$ the least priority in the union of the neighborhoods of the selected $h=\sigma(g)$ belongs to their intersection. Conditional on the common chosen position $\sigma(v)$, the selected observations equal $(Z^{\sigma(v)}_{g-v})_{g\in E}$, of exactly the target joint law by stationarity. Thus the finite observations have total variation error at most $\eps$. Match the finite partition of $W_0$ to that of $X$ by an atomless isomorphism, as in Lemma~\ref{lem:braire}. The tests at $0,u$ put the conjugated shift arbitrarily near $T_0$ in the weak topology, since the target law at those two indices is the graph law of $T_0$. The other tests give the desired finite approximation.

For Baire category, choose a countable basis of open sets $U$ in the product of the relation space and the law space. Let $D_U$ be the set of $T$ admitting an allowed pair in $U$, and $O_{U,m}$ the set of $T$ admitting a realized pair at some $n\ge m$ in $U$. The latter is open. The finite approximation gives $D_U\subseteq\overline{O_{U,m}}$. Hence $O_{U,m}\cup(\operatorname{Aut}(X,\mu)\setminus\overline{D_U})$ is open dense. The intersection over $U,m$ yields all allowed pairs as subsequential limits.
\end{proof}

\begin{corollary}\label{cor:rates}
For fixed $\phi_1,\ldots,\phi_m$, every $\lambda\in[0,1]^m$ is generically realized as simultaneous interpolation rates between the diagonal $\Delta$ and independence $\mu^2$ at the corresponding times if and only if for every permutation $\pi$ there is a relation limit $R$ for which, writing $v_i=e_i+R$,
\[
 \Z u\cap\langle v_1,\ldots,v_m\rangle=\{0\},\qquad
 v_{\pi(i)}\notin\langle v_{\pi(i+1)},\ldots,v_{\pi(m)}\rangle\ (1\le i\le m).
\]
Realization means that a common subsequence gives the pair laws $(1-\lambda_i)\Delta+\lambda_i\mu^2$. For each fixed rates vector the realizing set is a dense $G_\delta$ when the stated all-rates criterion holds.
\end{corollary}
\begin{proof}
For necessity choose a nonperiodic weakly mixing map in the common residual set for the countable rate vectors $\lambda_{\pi(i)}=\eps^i$, $\eps\downarrow0$. Pass to relation and full joint-law limits for each $\eps$. For the process on $\Gamma$, the function $d(g)=\Pr(Z_g\ne Z_0)$ is symmetric and subadditive by stationarity, and $d(v_{\pi(i)})=\eps^i$, $d(ku)=1$ for $k\ne0$ by atomlessness and nonperiodicity. Now pass to a convergent subsequence of the relation limits as $\eps\to0$ (the set of these limits is compact). Any prohibited relation in the final limit holds for all large indices. A nonzero $ku=\sum a_jv_j$ would give $1\le\sum |a_{\pi(i)}|\eps^i$, while $v_{\pi(i)}=\sum_{j>i}b_jv_{\pi(j)}$ would give $\eps^i\le\sum_{j>i}|b_j|\eps^j$. Both contradict $\eps\to0$. Pair-law limits identify the probabilities of equality exactly; no application of weak convergence to the diagonal indicator is needed.

For sufficiency express $\Gamma=\Z u\oplus V$, $V=\langle v_i\rangle$, using the relation limit corresponding to a decreasing ordering of the rates. Let $V_k=\langle v_{\pi(i)}:i>k\rangle$ for $0\le k\le m$. Choose independent $\mu$-distributed $\xi_b$ on the cosets of $V_k$ in $V$ and set $Z_{au+v}=T^a\xi_{v+V_k}$. This is an allowable stationary process from Theorem~\ref{thm:generic}; its rates are $1$ for the first $k$ indices and zero for the rest. Mix these laws with weights $1-\lambda_{\pi(1)}$ for $k=0$ and $\lambda_{\pi(k)}-\lambda_{\pi(k+1)}$ for the positive $k$, with $\lambda_{\pi(m+1)}=0$. By Theorem~\ref{thm:generic}, one residual set works for every rates vector. The set for one fixed rates vector is itself $G_\delta$ by the countable rectangle tests with arbitrary positive precision and arbitrary lower bounds on the subsequence indices.
\end{proof}
This criterion answers \cite[Question 1.4]{Z}. The sufficient condition in \cite[Theorem 1.5]{Z} with a unique limit for every integer combination is not imposed here. Even for $(n,2n)$ and $(2n,n)$ on alternating indices, the two separate relation limits are needed to reach all rate pairs.

\paragraph{A single fixed rates vector.}
For a fixed $\lambda$, the necessary and sufficient condition is that some relation limit $R$ admit a stationary random equivalence relation $\sim$ on $\Gamma$, invariant under translating by $u$ in each sample, with $g\not\sim g+ku$ for every $g$ and every $k\ne0$, and with
\[
 \Pr(0\sim v_i)=1-\lambda_i,\qquad
 \Pr(0\sim v_i+ku)=0\quad(k\ne0).
\]
Necessity follows by taking equality of the values in a limiting process for a nonperiodic map, since product marginals give measure zero to each fixed graph of a nonzero iterate. Conversely the $u$-action on equivalence classes is free, so for each $u$-orbit of classes assign an independent $\mu$-sample to a chosen representative class and apply $T^k$ when moving $k$ positions in that orbit. A countable enumeration makes the representative selection measurable; independence and $T$-invariance make the conditional law independent of the representatives. The process is stationary, satisfies the graph condition, and its $(0,v_i)$ marginals are exactly the desired mixtures by the displayed restrictions. Theorem~\ref{thm:generic} gives generic realization. The equivalence-relation criterion can also be phrased as consistency of finite linear constraints on probabilities of finite equivalence relations, by compactness of the closed subspace of equivalence relations in the binary product space.

\section{A tail-span dichotomy and independent proper subconfigurations}
Fix any sequence $(a_j)\subset\Z^d$. Its rational tail spans eventually stabilize to a subspace $V=\bigcap_N\operatorname{span}_{\mathbb Q}\{a_j:j\ge N\}$. A block generator is a sum over a nonempty finite index set; successive generators use ordered disjoint index sets.

\begin{theorem}\label{thm:tail}
For zero-constant polynomial maps $Q_0=0,Q_1,\ldots,Q_\ell$ as in Theorem~\ref{thm:comb}, if their restrictions to $V$ have at least three distinct values as maps, the uniform-density and small-intersection conclusions of that theorem hold on a finite-sums set generated by one block sequence of $(a_j)$. The exceptional-set assertion holds if the original maps are distinct. For scalar polynomials a generic transformation can be prescribed after $(a_j)$ is fixed. There is also a single weakly mixing transformation and a single block sequence for that $(a_j)$ which work for every such integer polynomial configuration and every sufficiently small prescribed density, after passing to a configuration- and density-dependent tail.
If the restrictions have at most two distinct values as maps, then for every probability-preserving $\Z^s$-action and set of measure $\delta$, the supremum of the intersection over every block finite-sums set is at least $\delta^2$. The same lower bound applies to upper Banach intersection densities for a set of upper Banach density $\delta$.
\end{theorem}

\begin{proof}
Discard the initial terms before stabilization and identify the lattice $V\cap\Z^d$ with $\Z^r$. For any integer $e\ge1$, every tail contains a block sum in $e\Z^r$ outside any chosen proper subspace $W$. Choose a linear form vanishing on $W$ which is nonzero at infinitely many terms. Passing to infinitely many terms of the same sign under that form and of the same residue modulo $e$, the sum of $e$ of them has the required properties. By successive choices one obtains a block sequence in $e\Z^r$ whose every tail spans $V$, even with each consecutive group of $r$ selected vectors linearly independent. The finite sums of any such tail are Zariski dense. Indeed if a degree $m$ polynomial vanishes on them, take its $m$-fold finite difference based at one term and with directions from $m$ mutually disjoint later basis blocks. Every value in that difference is a nonempty finite sum. The result is the polarization of the top part (times $m!$), which then vanishes on all basis choices, contradiction. Constant polynomials cause no difficulty. Thus fix, in each tail and for each $e$, a sequence $w_n$ of admissible block sums, in $e\Z^r$, along which each nonzero integer polynomial is eventually nonzero, by testing products of successively longer initial lists. Bounded sets may also be avoided.

Apply Theorem~\ref{thm:generic} to the countable sequences of all positive-degree monomials in $w_n$. Their only relation limit (including the constant direction) is zero. Melleray's extension theorem \cite[Corollary 3.8]{Melleray}, applied to $\Z\le \Z\times\Z/P\Z$ for each prime $P$, permits us to add the residual requirement that $T$ commute with a free cyclic action $R$ of order $P$. We may also require weak mixing. Identify the formal group of time sequences with integer polynomials, including the constants. For independent uniform $z$ in $\Z/P\Z$ and $x$ of law $\mu$,
\[
 Z_q=T^{q(0)}R_{(q(b)-q(0))z}x
\]
is an admissible stationary process for every fixed $b\in\Z^r$. Indeed adding $h$ to all indices can be absorbed by replacing $x$ by $T^{h(0)}R_{(h(b)-h(0))z}x$, a change preserving its conditional law given $z$. Choose $\lambda$ as in Theorem~\ref{thm:comb}, separating the different restrictions and also the different original maps when needed; then choose $b$ so that the distinct scalar restrictions have distinct values at $b$. For $t\in P\Z^r$ the translated polynomial $q(X)=p_i(X+t)$ has $q(b)-q(0)\equiv p_i(b)\pmod P$. Along the candidate sequence in the unused tail with $e=P$, use the preceding generic limit for the old sums $t$, and repeat the finite average induction of Lemma~\ref{lem:ip}. The norms of new generators can exceed twice the sum of earlier norms to ensure distinct sums. The resulting limiting translations yield the same weighted sphere construction, since there are three distinct values. Boundary-null coding then gives the density conclusion and, using distinct original polynomials, the same PET argument on all of $\Z^d$.

For the simultaneous assertion, use a separate probability space with fixed free cyclic action for each pair $(P,b)$, and consider the product of their automorphism centralizers. The finite approximation in Theorem~\ref{thm:generic} works equivariantly for finitely many such coordinates at once along the same $w_n$: independently sample $x$ and $z$ at each position in each coordinate, leave priorities and $z$ fixed by the cyclic action, and let it act diagonally on the $x$'s. The observation at the origin is equivariant and its finite names can be matched by the equivariant atom isomorphism of Lemma~\ref{lem:braire}, including the finite-action fibers. The target test probabilities depend continuously on the chosen coordinate automorphisms. Hence finite approximation at arbitrarily late indices is open dense in this product, for all choices of tails, moduli, finite coordinates and rectangle tests from dense countable algebras. Intersect these conditions and the residual weak mixing conditions in each coordinate, giving a weakly mixing product transformation. At stage $j$ impose the first $j$ tests in the first $j$ introduced coordinates. Choose the new generator from the used indices' tail with the modulus equal to the product of all introduced primes. In a newly introduced coordinate only sums of generators chosen after its introduction enter the induction, so all used $t$ satisfy its congruence requirement. Add translated tests for these old sums at each stage and make the new errors summable. In every coordinate this gives a joint IP limit valid for all measurable rectangles on its tail. Choose a coordinate $(P,b)$ and an exact-measure subset of the desired cyclic fibers for each individual polynomial configuration and density; pull that set back to the product. Thus one common sequence and transformation suffice, and strict-model coding works as above in the product system. This existence proof does not require Melleray's extension theorem.

For the converse, after the chosen block sequence reaches $V$, the intersection is just one set or its intersection with a single polynomial translate by a zero-constant vector polynomial $Q$. In the Stone--Čech compactification of the discrete $\Z^d$, the nested intersection of the closures of tail finite-sums sets is a nonempty compact subsemigroup: adding a fixed finite sum of one tail to any sufficiently late tail finite sum still gives a sum in the first tail. It contains an idempotent $\mathfrak p$ by the Ellis lemma. Schnell's polynomial projection theorem \cite[Theorem 5.1]{Schnell} applies to the commuting coordinate unitaries and the zero-constant components of $Q$. The $\mathfrak p$-limit of the two-fold correlation is $\langle P1_A,1_A\rangle=\|P1_A\|_2^2\ge\delta^2$, since the orthogonal projection $P$ fixes constants. The desired supremum is at least this limit. For a set of upper Banach density $\delta$, take empirical shift measures on boxes where the density tends to $\delta$, and a subsequential limit on the compact binary shift. The origin cylinder has measure $\delta$ and intersection probabilities are bounded above by the associated upper Banach densities, so the measured lower bound transfers.
\end{proof}

\begin{theorem}\label{thm:proper}
Let $p_1,\ldots,p_\ell$ be linearly independent zero-constant integer polynomials in finitely many input variables, $\ell\ge2$, and put $p_0=0$. Each sufficiently small $\delta>0$ admits an invertible weakly mixing system, a set $A$ of measure $\delta$, and an IP limit along a finite-sums set, such that all proper subconfigurations $J\subsetneq\{0,\ldots,\ell\}$ have limiting intersections exactly $\delta^{|J|}$, while the full intersection is bounded by $\exp(-c\log^2(1/\delta))$ on the whole finite-sums set. There is also a set of uniform density $\delta$ in $\Z$ with the analogous limits and bound for uniform densities. The large-intersection exceptional-set assertion of Theorem~\ref{thm:comb} also holds. If the restrictions to the tail span of a prescribed sequence are linearly independent, the generators can be taken as successive blocks of that sequence.
\end{theorem}

\begin{proof}
Choose a large prime $P>\ell$ such that the positive-degree coefficient matrix still has full rank modulo $P$; such primes exist by any nonzero maximal minor. Let $K=\Z/P\Z$ and choose linear functionals $L_i$ on the coefficient space with $L_i(p_j)=1_{i=j}$. Use the subgroup of fiber translations determined, via the dual coefficient pairing, by
\[
 z\in H_0=\{(z_1,\ldots,z_\ell)\in K^\ell:\ \textstyle\sum_i z_i=0\},
 \qquad D_z(q)=\sum_i z_iL_i(q-q(0)).
\]
Lemma~\ref{lem:braire} applies to its image subgroup in $K^D$; uniform measure pushes from $H_0$ to this subgroup. Arrange a rigid weakly mixing map $S$ commuting with $R$ by also imposing the lemma with the trivial subgroup and $q(X)=X$. In one input variable, repeat Lemma~\ref{lem:ip}. In several variables, and with a prescribed block sequence, use the candidate sequences from the tail-span proof, choosing an arbitrary sequence with full tail span when none is prescribed. Use Theorem~\ref{thm:generic} with the stationary translations $T^{q(0)}R_{D_z(q)}x$ in place of the evaluations at $b$. The coefficient functionals $L_i$ are taken in lattice coordinates on the tail span. Melleray's theorem supplies the free cyclic action and the generic requirement of a rigidity sequence follows from Theorem~\ref{thm:generic} applied to the times $n$, taking the identity coupling. Translation by $t\in P\Z^r$ does not change the positive-degree coefficients modulo $P$, so the same finite average induction applies. Impose at every selection for every old sum $t$ that all differences $|p_i(n_j+t)-p_k(n_j+t)|$ for $i\ne k$ exceed $j$. For fixed $t$, every difference minus any one of the finitely many disallowed integer values is a nonzero polynomial on the tail span; it is eventually nonzero along the candidate sequence. Thus all pairwise time differences diverge along the final IP limit. The limiting fiber labels are $(y,y+z_1,\ldots,y+z_\ell)$, uniform on the hyperplane $\sum_{i=1}^\ell y_i=\ell y_0$ in $K^{\ell+1}$. Every $\ell$ of its coordinates form a uniform independent vector, since each coefficient is nonzero.

Take a set $B\subset K$ of density $\beta>\delta$ with no nonconstant solutions to this hyperplane equation wholly in $B$. The digit sphere construction of Theorem~\ref{thm:weak}, now with base $\ell h$, prohibits carries and forces all digit vectors in the resulting convex average to coincide; the same dependence $\beta\ge\exp(-C\sqrt{\log P})$ holds. For uniform fiber labels, every proper configuration hits $B$ with probability $\beta^{|J|}$ and the full one with probability $\beta/P^{\ell-1}$.

We realize these probabilities with exact densities. The $\Z\times K$ action of $S$ and $R$ is free and ergodic: a fixed point of $S^mR_b$ for $m\ne0$ would be fixed by $S^{mP}$, impossible off a null set. Weiss's free strictly ergodic model theorem \cite[Theorem 2]{Weiss} gives a topologically free strictly ergodic model. The $\Z$ subaction is uniquely ergodic: averaging an $S$-invariant measure by $K$ gives the unique invariant measure of the full action, and ergodicity under $S$ means that this measure is an extreme point among $S$-invariant probabilities. Each point has a null-boundary small open ball whose $K$ translates are disjoint (choose a radius at which the sphere has zero measure). From a finite subcover, select the first ball that meets each orbit, excluding all translates of previous balls at each stage. This produces a null-boundary measurable fundamental domain. Let $U$ be the set of points with labels in $B$ using this domain.

Independently take a strictly ergodic model of a Bernoulli transformation $M$ and a null-boundary set $W$ of measure $\tau=\delta/\beta$, obtainable by the exact-measure construction above. The product of the two topological systems is uniquely ergodic. Every invariant measure is a joining with the specified marginals. Along the rigidity sequence of $S$, invariance and Cauchy--Schwarz allow replacing $f\circ S^{k}$ by $f$ in the joining integral of its product with $g\circ M^{k}$. Conditional expectation in the $M$ coordinate then gives the product integral, since the Bernoulli system is mixing. Thus the joining is the product. The measured product is weakly mixing as both factors are.

Set $A=U\times W$. Along the IP limit, the separated times in the Bernoulli factor contribute independently, because finite-coordinate approximations become disjoint for all sufficiently separated times. Thus all proper limiting intersection probabilities are $\beta^{|J|}\tau^{|J|}=\delta^{|J|}$. The full probability tends to $\beta P^{-(\ell-1)}\tau^{\ell+1}$. This is at most $P^{-(\ell-1)}$, so with the prime choice made in Theorem~\ref{thm:weak} and a sufficiently far tail there is a bound of the asserted log-squared form. The exact densities in the integer coding follow from unique ergodicity and null boundaries as before, and equal the measured probabilities for every finite configuration and time. The exceptional-set assertion follows by applying the PET argument to the weakly mixing product.
\end{proof}

\paragraph{Example.} With $p_1(t)=t$, $p_2(t)=t^2$, $P=7$, and $B=\{0,1,3\}$, direct enumeration modulo $7$ gives only constant three-term progressions in $B$. Here the two-point IP limits are all $9/49$ and the three-point limit is $3/49$, smaller than $27/343=(3/7)^3$. No thinning factor is needed for this example.

\section{Direct construction on fixed generators}
\begin{theorem}\label{thm:fixed}
Let integer generators satisfy $N_1\ge 10^{10}$ and $N_{j+1}\ge N_j^4$. Put $p(t)=t^2$ and $q(t)=t^3+2t^2$. There are an invertible weakly mixing system and a set $A$ of measure $2/3$ such that for every $t\in\FS(N_j:j\ge1)$,
\[
 \left|\mu(A\cap T^{-p(t)}A\cap T^{-q(t)}A)-2/9\right|<1/1000.
\]
There is also $E\subset\Z$ with uniform density $2/3$, whose corresponding triple intersections all have uniform density within $1/100$ of $2/9$. In particular both constructions give triple intersections less than $1/4$ over the entire prescribed finite-sums set.
\end{theorem}

\begin{proof}
Let $K=\Z/3\Z$, $B=\{0,1\}$, and let $T$ denote the left shift on $K^\Z$. Start with the uniform Bernoulli law $\mu_0$. For step $j$, write $N=N_j$, $m=\lceil\sqrt N\rceil$, and $L_j=mN^3$. Fill the line by iid blocks of length $L_j$ and give the block boundaries a uniform random offset. In a block pick independent $X\sim\mu_{j-1}$ and $z$ uniform in $K$. For each index
\[
 h=h_0+Nh_1+N^2h_2+N^3h_3,\qquad
 0\le h_0,h_1,h_2<N,\qquad 0\le h_3<m,
\]
place the symbol $X_{h_0}+h_2z$. The resulting law $\mu_j$ is stationary and invariant under global addition of any element of $K$. When a contiguous window of length $l$ avoids the least-significant-digit boundary, its law even conditional on position is its law under $\mu_{j-1}$, by stationarity and global addition invariance. The total variation change of this marginal is therefore at most $(l-1)/N_j$. These changes are summable and give a consistent stationary limit $\mu$ with uniform marginal.

This shift is weakly mixing. For two fixed windows separated by $L_j$ at stage $j$, except on a set of offset probability at most $(l-1)/N_j$ for windows of length at most $l$, they read the same internal offsets in independent adjacent blocks; their joint law is the product under $\mu_{j-1}$. Later stages change this marginal by at most $(L_j+l)\sum_{k>j}N_k^{-1}=O(N_j^{-1/2})$. Window approximation gives a sequence of correlations converging to independence for all measurable events, which precludes nonconstant eigenfunctions.

To keep all old and new finite sums let $S_{j-1}=\sum_{i<j}N_i$ and, for $a\in K$, define
\[
 f_{j,t}(a)=\mu_j(X_0\in B,\ X_{p(t)}+a\in B,\ X_{q(t)}+2a\in B).
\]
Let $M$ take a function on $K$ to its constant average. Then $f_{j,0}=(2/3,0,0)$ in the order $a=0,1,2$, so $M f_{j,0}=2/9$. For $0\le t\le S_{j-1}$, direct expansion gives
\[
\begin{aligned}
 p(t+N)&=t^2+2tN+N^2,\\
 q(t+N)&=q(t)+(3t^2+4t)N+(3t+2)N^2+N^3.
\end{aligned}
\]
Outside offsets causing a carry for either expression, all three sampled symbols are in one block. The least-significant digits give exactly the original lags $0,p(t),q(t)$; the additional shifts in the second and third labels are $z$ and $(3t+2)z=2z$ in $K$. Their common shift $h_2z$ does not affect the conditional joint distribution, by invariance of $\mu_{j-1}$, and averaging $z$ gives $M f_{j-1,t}$. The $q$-shift dominates the $p$-shift in every digit, so the union of bad offsets is bounded by summing the four digit-overflow probabilities for $q(t+N)$. Consequently
\[
\begin{aligned}
 \|f_{j,t+N}-M f_{j-1,t}\|_\infty&\le e_j,\\
 \|f_{j,t}-f_{j-1,t}\|_\infty&\le e_j,\qquad
 e_j=\frac{q(S_{j-1})+3S_{j-1}^2+7S_{j-1}+2}{N_j}
     +\frac1{\lceil\sqrt{N_j}\rceil}.
\end{aligned}
\]
The second bound also follows directly from the contiguous-window bound at lag $q(t)$. All digit additions used above are admissible below their digit bases because $S_{j-1}\le 2N_{j-1}$ for $j\ge2$, $N_j\ge N_{j-1}^4$, and $N_1\ge10^{10}$; for $j=1$ use $S_0=0$. Induction shows every nonempty finite sum of the first $j$ generators has all three coordinates of $f_{j,t}$ within $\sum_{k\le j}e_k$ of $2/9$: the empty previous sum has constant average $2/9$, while other previous sums stay close under both the identity and $M$. Now $e_1\le 2/N_1+1/\sqrt{N_1}$; for $j\ge2$ the numerator is at most $50N_{j-1}^3$, giving $e_j\le50/N_{j-1}+1/\sqrt{N_j}$. The sum is below $1/1000$. Passing to the limit and then taking $a=0$ proves the measured assertion for $A=\{X_0\in B\}$.

In a Jewett--Krieger model choose an exact-measure boundary-null replacement for $A$ with symmetric difference below $1/1000$. Each triple probability changes by less than $3/1000$. The orbit coding used in Theorem~\ref{thm:comb}, with the identity homomorphism, gives the claimed deterministic uniform densities.
\end{proof}

\begin{corollary}
The prescribed generators in Theorem~\ref{thm:fixed} include sequences with irrational spectrum in the sense of Holikov--Shalom \cite[Definition 2.9]{HS}; these examples therefore belong to the negative side of their Question~1.
\end{corollary}
\begin{proof}
For $N_1=10^{10}$ and $N_{j+1}=N_j^4$, use $\alpha=\sum_jN_j^{-1}$. Its decimal expansion has isolated ones separated by unbounded gaps, so it is irrational. Divisibility gives $\|N_j\alpha\|_{\mathbb R/\mathbb Z}\le 2N_j^{-3}$. The deviations of $(1+\exp(2\pi iN_j\alpha))/2$ from $1$ are summable, so a sufficiently late infinite product is nonzero, as required by the spectrum criterion. More generally, for the growth condition alone each closed interval of radius $N_j^{-2}$ centered at a grid point of denominator $N_j$ contains at least two disjoint such intervals at level $j+1$. The nested intervals form an uncountable family of limit points, so one can select an irrational $\alpha$. Then $\|N_j\alpha\|_{\mathbb R/\mathbb Z}\le N_j^{-1}$, again summable. This is the spectrum of the sequence, not an irrational eigenvalue of the weakly mixing transformation. The full classification in Question~1 is not asserted.
\end{proof}

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\bibitem{BZ} V. Bergelson and R. Zelada, \emph{Sets of large values of polynomial multi-correlation functions}, arXiv:2605.23050v1, \url{https://arxiv.org/abs/2605.23050}.
\bibitem{Z} R. Zelada, \emph{Coexistence of mixing and rigid behaviors in ergodic theory}, arXiv:2504.17555v2, \url{https://arxiv.org/abs/2504.17555}.
\bibitem{HS} B. Holikov and O. Shalom, \emph{IP$_{\rm rat}$-polynomial recurrence and large intersections}, arXiv:2607.09358v1, \url{https://arxiv.org/abs/2607.09358}.
\bibitem{Weiss} B. Weiss, \emph{On the Jewett--Krieger theorem for amenable groups}, \url{https://arxiv.org/abs/2501.04445}.
\bibitem{Melleray} J. Melleray, \emph{Extensions of generic measure-preserving actions}, Ann. Inst. Fourier, \url{https://doi.org/10.5802/aif.2859}.
\bibitem{Schnell} C. Schnell, \emph{Idempotent ultrafilters and polynomial recurrence}, \url{https://www.math.stonybrook.edu/~cschnell/pdf/papers/plimits.pdf}.
\end{thebibliography}
\end{document}